\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{problem}[theorem]{Problem}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{thmCp}{Theorem C$'$}
\newtheorem*{thmD}{Theorem D}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\cP}{\mathcal{P}}

\begin{document}

\hypersetup{pdftitle={Irrationality and linear independence of Lambert series over squarefree exponents at even
bases},pdfauthor={Shawn Krisman}}

\title[Lambert series over squarefree exponents]{Irrationality and linear independence of Lambert series over
squarefree exponents at even bases}

\author{Shawn Krisman}

\subjclass[2020]{Primary 11J72; Secondary 11A25, 11N25}
\keywords{irrationality, linear independence, Lambert series, squarefree numbers, Erd\H{o}s problem 257}

\begin{abstract}
For an integer $b\ge2$ let $S(b)=\sum_{n\ \mathrm{squarefree}}1/(b^n-1)$. We prove that $1,S(b),S(b^2),S(b^3),\dots$
are linearly independent over $\QQ$ for every even $b$. More generally, if $b$ has a prime factor $\ell\le s$, the
same holds for the sums over $s$-free exponents. When every prime factor of $b$ is at most $s$ (for squarefree
exponents: $b$ a power of $2$), this follows from a theorem of Duverney and Tachiya; their corollary states the case
$b=q^k$ with $2\le q\le s$. The new cases are the bases $b$ with one prime factor $\le s$ and another $>s$, for
instance $b=6,10,12,\dots$ for squarefree exponents and $b=10,14,15,20,21,\dots$ (including odd bases) for cubefree
exponents. The method is the Chowla--Erd\H{o}s method
in the form of Duverney and Tachiya, with one change. Their hypothesis that $b^m$ divides the coefficients is replaced
by divisibility by $\ell^m$ for a single prime $\ell\mid b$, and the integrality step is replaced by an $\ell$-adic
valuation argument. For squarefree exponents and odd $b$ the question remains open, and we explain why the method
gives nothing there.
\end{abstract}

\maketitle

\section{Introduction}

Erd\H{o}s and Graham \cite[p.~62]{EG80} asked whether $\sum_{n\in A}1/(2^n-1)$ is irrational for every infinite set
$A\subseteq\NN$. This is Erd\H{o}s Problem \#257 \cite{EP257}, and it is open. Erd\H{o}s \cite{Erd48} proved the case
$A=\NN$ at every integer base $t>1$; he stated it for $|t|>1$, and the case $t<-1$ was completed by Vandehey
\cite{Van13}. In \cite{Erd68} Erd\H{o}s proved irrationality at integer bases $t\ge2$ for sets $A$ of pairwise
coprime integers with $\sum_{n\in A}1/n<\infty$. For
an integer $b\ge2$ and $A\subseteq\NN$ put
\[
  S_A(b):=\sum_{n\in A}\frac{1}{b^n-1}=\sum_{m\ge1}f_A(m)\,b^{-m},\qquad f_A(m):=\#\{d\mid m:\ d\in A\}
\]
(Lemma~\ref{lem:lambert}). For $s\ge2$ let $A_s$ be the set of $s$-free integers, those not divisible by $p^s$ for
any prime $p$. Note that $1\in A_s$. Write $S_s(b):=S_{A_s}(b)$ and $S(b):=S_2(b)$ (squarefree exponents). Then
$f_{A_2}(m)=2^{\omega(m)}$, where $\omega(m)$ is the number of distinct prime factors of $m$.

\begin{thmA}
If $b\ge2$ is even, then $S(b)=\sum_{n\ \mathrm{squarefree}}1/(b^n-1)$ is irrational.
\end{thmA}

\begin{thmC}
If $b\ge2$ is even, then the numbers $1,S(b),S(b^2),S(b^3),\dots$ are linearly independent over $\QQ$.
\end{thmC}

\begin{thmCp}
Let $s\ge2$, and let $b\ge2$ have a prime factor $\ell\le s$. Then $1,S_s(b),S_s(b^2),S_s(b^3),\dots$ are linearly
independent over $\QQ$.
\end{thmCp}

Theorem~C is the case $s=2$ of Theorem~C$'$, and Theorem~A is the case $h=1$ of Theorem~C. We nevertheless give
Theorem~A its own proof (Section~\ref{sec:B}). That proof is shorter, it uses positivity instead of a second block,
and it extends to other multiplicative sets (Theorem~B). Theorem~C$'$ follows from a signed criterion, Theorem~D
(Section~\ref{sec:D}), together with a nonvanishing lemma (Section~\ref{sec:C}).

\subsection*{Prior work and what is new}
The method goes back to Chowla \cite{Cho47} and Erd\H{o}s \cite{Erd48}. Its modern form is due to Duverney
\cite{Duv11} and to Duverney and Tachiya \cite{DT19}. Let $q$ be an integer with $|q|>1$. In \cite[Thm.~1.1]{DT19} an
arithmetic function $\theta$ with a rational value $\sum\theta(n)q^{-n}$ is shown to vanish infinitely often in every
arithmetic progression. The key hypothesis (H1) there is that $q^m\mid\theta(n)$ whenever
$n=(e_{i_1}\cdots e_{i_m})^{\lambda}N$ with $\gcd(e_{i_1}\cdots e_{i_m},N)=1$, for large distinct elements $e_i$ of a
sequence $E$. Here $E$ is increasing, pairwise coprime, with $e_n\le n^{\mu}$ for some $\mu$; its elements need not be
prime. Theorem~1.2 of \cite{DT19} deduces that $1,\sum_n\theta(n)q^{-jn}$ ($1\le j\le h$) are linearly independent if
moreover $\theta(n)\ne0$ for large $n$ (and a growth condition holds, which $|\theta|\le\tau$ ensures).

For $\theta=F_s$ this reaches exactly the bases all of whose prime factors are at most $s$. On the one hand, $F_s(n)$
is a product of integers in $[1,s]$, so (H1) with $m=1$, $N=1$ fails if a prime $>s$ divides $q$. On the other hand,
let $|q|=\prod_{\ell}\ell^{c_\ell}$ with every $\ell\le s$, take $\lambda=1$, and let each $e_i$ be a product, over
$\ell\mid q$, of $c_\ell$ primes raised to the power $\ell-1$, using the $i$-th block of $\sum_\ell c_\ell$
consecutive primes (so $E$ is increasing, pairwise coprime, and $e_n\le n^{\mu}$ for suitable $\mu$). Since
$F_s(p^{\ell-1})=\min(\ell,s)=\ell$, we get $F_s(e_i)=|q|$, and $F_s(n)=|q|^mF_s(N)$ for every $n$ as in (H1). This is
not stated in \cite{DT19}, but it shows that their Theorem~1.2 already gives Theorem~C$'$ whenever every prime factor
of $b$ is at most $s$, for the bases $-b$ as well. Their Cor.~1.2, which treats the $\nu$ exponent families
$n,n^2,\dots,n^{\nu}$ simultaneously, assumes $|q|^{L}\le s$ with $L:=\operatorname{lcm}(1,\dots,\nu)$. For $\nu=1$
this is $2\le|q|\le s$, and it covers $b=q^k$. For squarefree exponents ($s=2$) all of this gives only $|q|=2^k$,
since $F_2$ takes only powers of $2$ as values. In particular \cite[Ex.~1.1]{DT19} proves that $1,S(2),S(4),\dots,
S(2^h)$ are linearly independent. So Theorems~A and~C are known when $b$ is a power of~$2$. Duverney
\cite[Thm.~2]{Duv11} introduced the signed two-block version of the argument, also under full $q$-divisibility.

The only new ingredient here is that a single prime $\ell\mid b$ suffices: the hypothesis $b^m\mid\theta(n)$ is
replaced by $\ell^m\mid\theta(n)$. In \cite{DT19} full divisibility makes the forced blocks contribute integers to the
base-$b$ expansion. With only $\ell$-divisibility they contribute non-integers. We replace the integrality step by
positivity (Theorem~B) or by an $\ell$-adic valuation count (Theorem~D). The new cases are:
\begin{itemize}[leftmargin=2em]
  \item squarefree exponents at even $b$ that are not powers of $2$, for instance $b=6,10,12,14,18$;
  \item $s$-free exponents at $b$ having a prime factor $\le s$ and a prime factor $>s$. For cubefree exponents this
    includes $b=10,14,15,20,21$ (the bases $6,12,18$ are covered by \cite{DT19} as just explained).
\end{itemize}
In particular Theorem~C$'$ reaches some odd bases, such as cubefree exponents at $b=15$.

The preprint \cite{tw26} (unrefereed, AI-assisted) proves that $1,R_1(b),R_2(b),\dots$ are linearly independent for
every $b\ge2$. Here $R_j(b)$ is the sum of $1/(b^n-1)$ over squarefree $n$ with exactly $j$ prime factors.
Equivalently, $\sum_n P(\omega(n))b^{-n}\notin\QQ$ for every nonconstant $P\in\QQ[x]$. Our number
$S(b)=1/(b-1)+\sum_{j\ge1}R_j(b)$ is an infinite combination of these, with coefficient $2^{\omega(n)}$, which is not a
polynomial in $\omega(n)$. It is not covered by \cite{tw26}. The Lean development \cite{Cook26} observes that the
normalisation $1\notin A$ makes all coefficients $2^{\omega(m)}-1$ odd. It records that adjoining $1$ removes this
parity obstruction, and leaves the irrationality open.

Luca and Tachiya \cite{LT17} prove linear independence results for iterated divisor sums of periodic coefficient
sequences, and restate the main theorem of \cite{LT14b}: $\sum a_n/(q^n-1)\notin\QQ$ for every eventually periodic
integer sequence $(a_n)$ that is not eventually zero. Two further papers of the Tachiya school we know only from their
zbMATH reviews; our automated downloads of the full texts were refused, and we did not obtain them otherwise.
According to these reviews, \cite{LT14a} proves that $1,\sum_n1/(q^{n^k}-1)$ ($1\le k\le K$) are linearly
independent, and \cite{Tac04} treats coefficient sequences of period two, over $\QQ$ and imaginary quadratic fields.
None of these papers, as described, concerns $s$-free exponents. The observation that one prime factor of the base
suffices is simple and may be known to experts. We claim novelty only to the extent of the search just described.

\subsection*{Odd bases}
For squarefree exponents and odd $b$ the method gives nothing. The coefficients $2^{\omega(n)}$ are units at every
odd prime $\ell\mid b$, and the Chinese remainder theorem can force only lower bounds on $\omega$
(Remark~\ref{rem:odd}).

\begin{problem}\label{prob:odd}
Is $\sum_{n\ \mathrm{squarefree}}1/(3^n-1)$ irrational? More generally, is $S(b)$ irrational for odd $b\ge3$?
\end{problem}

\subsection*{Notation}
$\tau(n)$ is the number of divisors of $n$, $v_\ell$ the $\ell$-adic valuation, and $p^k\parallel n$ means
$p^k\mid n$ and $p^{k+1}\nmid n$. A set $A\subseteq\NN$ has \emph{multiplicative indicator} if $1\in A$ and, for
coprime $u,v$, $uv\in A\iff(u\in A$ and $v\in A)$. For such $A$ put $c_A(p^k):=\#\{0\le i\le k:\ p^i\in A\}$.

\section{Lemmas}

\begin{lemma}\label{lem:lambert}
Let $A\subseteq\NN$ and let $x$ be an integer with $|x|\ge2$. Then
$\sum_{n\in A}1/(x^n-1)=\sum_{m\ge1}f_A(m)x^{-m}$, and the series converges absolutely. If $A$ has multiplicative
indicator, then $f_A$ is multiplicative with $f_A(p^k)=c_A(p^k)$. In particular
\[
  F_s(m):=f_{A_s}(m)=\prod_{p^k\parallel m}\min(k+1,s),\qquad 1\le F_s(m)\le\tau(m).
\]
\end{lemma}

\begin{proof}
We have $1/(x^n-1)=\sum_{k\ge1}x^{-nk}$, and $\sum_{n\in A}\sum_{k\ge1}|x|^{-nk}\le\sum_m\tau(m)|x|^{-m}<\infty$.
So the double series may be regrouped by $m=nk$. If $m=uv$ with $\gcd(u,v)=1$, the divisors $d$ of $m$ correspond
bijectively to pairs $(d_1,d_2)$ with $d_1\mid u$, $d_2\mid v$, and $d=d_1d_2\in A$ if and only if $d_1,d_2\in A$.
Hence $f_A(uv)=f_A(u)f_A(v)$. Clearly $f_A(p^k)=c_A(p^k)$. For $A_s$, $c_{A_s}(p^k)=\#\{0\le i\le\min(k,s-1)\}$. The
bound $1\le F_s\le\tau$ holds because $1\in A_s$.
\end{proof}

\begin{lemma}[divisor sums in a progression]\label{lem:tau}
Let $M,R\ge1$ with $\gcd(M,R)=1$, put $M^*=MR$, and let $c\ge1$ be an integer with $\gcd(c,M)=1$ and $c\le M^{*2}$.
Then
\[
  \frac1{M^*}\sum_{t=0}^{M^*-1}\tau(c+tM^*)\ \le\ R\,(4\log M^*+9).
\]
\end{lemma}

\begin{proof}
All the numbers $c+tM^*$ are at most $X:=2M^{*2}$. We use $\tau(n)\le2\#\{d\mid n:\ d\le\sqrt X\}$ for $n\le X$.
Fix $d\le\sqrt X$. If a prime $p$ divides both $d$ and $M$, no $n\equiv c\pmod{M^*}$ is divisible by $d$, since
$p\nmid c$. Otherwise $g:=\gcd(d,M^*)=\gcd(d,R)\le R$. The conditions $n\equiv c\ (M^*)$ and $d\mid n$ then define at
most one class modulo $\operatorname{lcm}(d,M^*)=dM^*/g$. So at most $XR/(dM^*)+1$ integers $n\le X$ satisfy them.
Summing over $d\le\sqrt X$ and using $\sum_{d\le\sqrt X}1/d\le1+\tfrac12\log X$,
\[
\begin{aligned}
  \sum_{t}\tau(c+tM^*)&\le2\frac{XR}{M^*}\Bigl(1+\frac12\log X\Bigr)+2\sqrt X\\
  &=4RM^*\Bigl(1+\frac{\log2}{2}+\log M^*\Bigr)+2\sqrt2M^*.
\end{aligned}
\]
Divide by $M^*$ and use $4(1+\frac12\log2)+2\sqrt2<9$ and $R\ge1$.
\end{proof}

\begin{lemma}[{\cite[Cor.~3]{RS62}}]\label{lem:primes}
$\pi(2Y)-\pi(Y)>3Y/(5\log Y)$ for $Y\ge20.5$.
\end{lemma}

\section{Irrationality by positivity: Theorems B and A}\label{sec:B}

\begin{thmB}
Let $A\subseteq\NN$ have multiplicative indicator. Let $b\ge2$, let $\ell$ be a prime dividing $b$, and let $a\ge1$.
Put $\cP:=\{p\ \text{prime}:\ \ell\mid c_A(p^a)\}$, and assume that $\#\{p\in\cP:\ p\le x\}\ge(\log x)^3$ for all
sufficiently large $x$. Then $S_A(b)\notin\QQ$.
\end{thmB}

\begin{proof}
Write $f=f_A$, so $1\le f\le\tau$ by Lemma~\ref{lem:lambert} and $1\in A$. Suppose $S_A(b)=\alpha/\beta$ with
$\alpha\in\ZZ$, $\beta\ge1$. Put $T_N:=\sum_{i\ge1}f(N+i)b^{-i}$ and $u_N:=\beta T_N$ for $N\ge0$.

\emph{Integrality and positivity.} $u_N=\alpha b^N-\beta\sum_{m\le N}f(m)b^{N-m}\in\ZZ$, and
$u_N\ge\beta f(N+1)/b>0$. Hence $u_N\ge1$.

\emph{Block identity.} Splitting $b^KT_N$ after $K$ terms gives, for $K\ge1$,
\begin{equation}\label{eq:block}
  u_{N+K}=b^Ku_N-\beta\sum_{j=1}^Kf(N+j)\,b^{K-j}.
\end{equation}

\emph{Choice of primes.} Choose $C_0\ge1$ with $C_0\ge2(a+1)(C_0+1)^{1/3}/\log2$, and put $\gamma:=(C_0+1)^{1/3}$.
Let $K$ be large, $Y:=C_0K^3$, and $x:=e^{\gamma K}$. Then $\#\{p\in\cP:\ p\le x\}\ge(\log x)^3=(C_0+1)K^3\ge
\pi(Y)+K^2$. So $\cP\cap(Y,x]$ contains $K^2$ primes $p_{j,i}$ ($1\le i,j\le K$), and $\log p_{j,i}\le\gamma K$.
Put $M:=\prod_{i,j}p_{j,i}^{a+1}$, so $\log M\le(a+1)\gamma K^3$.

\emph{Forcing.} By the Chinese remainder theorem choose $r\in[0,M)$ with
$r+j\equiv p_{j,i}^a\pmod{p_{j,i}^{a+1}}$ for all $i,j$. Let $N\equiv r\pmod M$. Then $p_{j,i}^a\parallel N+j$ for
$i=1,\dots,K$. By multiplicativity $f(N+j)$ is divisible by $\prod_ic_A(p_{j,i}^a)$, hence by $\ell^K$
($1\le j\le K$). Since also $\ell^K\mid b^K$, \eqref{eq:block} gives $\ell^K\mid u_{N+K}$. As $u_{N+K}\ge1$, we get
\begin{equation}\label{eq:lower}
  T_{N+K}\ \ge\ \ell^K/\beta\ \ge\ 2^K/\beta.
\end{equation}

\emph{Averaging.} Let $L:=\lceil\log_2(8M)\rceil$, so $L\le(a+1)\gamma K^3/\log2+4\le\frac12C_0K^3+4$, and
$K+L\le Y$ for large $K$. Put $N_t:=r+tM$ for $0\le t<M$. For $1\le i\le L$ and each $p=p_{j,i'}$,
\[
  N_t+K+i\equiv p^a+K+i-j\equiv K+i-j\not\equiv0\pmod p,
\]
because $1\le K+i-j\le K+L-1<Y<p$. Hence $\gcd(N_t+K+i,M)=1$. Lemma~\ref{lem:tau} with $R=1$ and $c=r+K+i\le M+Y\le
M^2$ gives $\frac1M\sum_t\tau(N_t+K+i)\le4\log M+9$. Multiplying by $b^{-i}$ and summing over $i\le L$, some $t$
satisfies $\sum_{i\le L}f(N_t+K+i)b^{-i}\le4\log M+9$. For $i>L$ we use $f(n)\le\tau(n)\le2\sqrt n$ and
$N_t+K+i\le M^2+K+i$:
\[
  \sum_{i>L}f(N_t+K+i)b^{-i}\le\sum_{i>L}2\bigl(M+\sqrt{K+i}\bigr)2^{-i}\le\frac{2M}{2^L}+2\sum_{i>L}\sqrt{2i}\,2^{-i}\le1,
\]
for large $K$, since $L\ge K$ and $L\to\infty$. Hence $T_{N_t+K}\le4\log M+10\le4(a+1)\gamma K^3+10$.

\emph{Contradiction.} With $N=N_t$, \eqref{eq:lower} gives $2^K\le\beta\,(4(a+1)\gamma K^3+10)$. This is false for
large $K$.
\end{proof}

\begin{proof}[Proof of Theorem~A]
Take $A=A_2$, $\ell=2$, $a=1$. Then $c_A(p)=2$ for every prime $p$, so $\cP$ is the set of all primes, and
$\pi(x)\ge(\log x)^3$ for large $x$.
\end{proof}

\begin{remark}
Theorem~B also gives $S_s(b)\notin\QQ$ when $b$ has a prime factor $\ell\le s$. Take $a=\ell-1$; then
$c_{A_s}(p^{\ell-1})=\min(\ell,s)=\ell$ for all $p$. As a sanity check, $A=\NN$ gives $f_A=\tau$ and
$c_{\NN}(p^{\ell-1})=\ell$ for every $p$ and every prime $\ell\mid b$, so Theorem~B recovers Erd\H{o}s's theorem
\cite{Erd48} that $\sum_n1/(b^n-1)\notin\QQ$ at every base $b\ge2$.

The density hypothesis matters for sets such as $A=\{n\ \text{squarefree}:\ p\mid n\Rightarrow p\in\cP_0\}$, where
$\cP_0$ is a set of primes. Here $c_A(p)=2$ if $p\in\cP_0$ and $c_A(p)=1$ otherwise, so with $\ell=2$ and $a=1$ we get
$\cP=\cP_0$. Hence $S_A(b)\notin\QQ$ for every even $b$ as soon as $\#\{p\in\cP_0:\ p\le x\}\ge(\log x)^3$ for large
$x$. If moreover $\#\{p\in\cP_0:\ p\le x\}\le(\log x)^4$, this lies outside \cite{DT19}: their (H1) with $m=1$, $N=1$
forces every large $e_i$ to have a prime factor in $\cP_0$, so $e_n$ grows faster than every power of $n$, whereas
their class requires $e_n\le n^{\mu}$. Positivity ($1\in A$, $f\ge1$) is essential in Theorem~B; see
Remark~\ref{rem:controls}(a).
\end{remark}

\section{A signed $\ell$-adic criterion: Theorem D}\label{sec:D}

\begin{thmD}
Let $b\ge2$, let $\ell$ be a prime dividing $b$, and fix $a\ge1$. Let $\Theta:\NN\to\ZZ$ satisfy
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.5em]
  \item[\textup{(G)}] $|\Theta(n)|\le C\,\tau(n)$ for all $n\ge1$;
  \item[\textup{(F$_a$)}] there is $y_0$ such that $\ell^m\mid\Theta(n)$ whenever there are $m$ distinct primes
    $p>y_0$ with $p^a\parallel n$.
\end{enumerate}
If $\sum_{n\ge1}\Theta(n)b^{-n}\in\QQ$, then for every $Q\ge1$ and $B\in\ZZ$ there are infinitely many $n\equiv B
\pmod Q$ with $\Theta(n)=0$.
\end{thmD}

The hypothesis is the exact-power form used in \cite[(H1)]{DT19} and \cite{Erd48}. The plainer hypothesis
``$\ell^m\mid\Theta(n)$ whenever $m$ distinct primes $>y_0$ divide $n$'' is false for $F_s$ when $s\ge3$: for example
$F_3(p^2)=3$ is odd.

\begin{proof}
Write $\sum\Theta(n)b^{-n}=\alpha/\beta$ with $\beta\ge1$. Let $e:=v_\ell(b)\ge1$, $v:=v_\ell(\beta)$, and
$T_N:=\sum_{i\ge1}\Theta(N+i)b^{-i}$. As before, $\beta T_N=\alpha b^N-\beta\sum_{n\le N}\Theta(n)b^{N-n}\in\ZZ$. Fix
$n_1$; we find $n_0>n_1$ with $n_0\equiv B\pmod Q$ and $\Theta(n_0)=0$.

\emph{Layout and forcing.} Let $K$ be large, $Y:=K^3$, and $L:=Y-2K-1$. Consider the positions:
\begin{itemize}[leftmargin=2em]
  \item block~1: $N+1,\dots,N+K$;
  \item the free position $n_0:=N+K+1$;
  \item block~2: $n_0+1,\dots,n_0+K$.
\end{itemize}
Reserve distinct primes in $(Y,2Y]$: $e(K+1)$ of them for each block-1 position and $e(2K+1)$ for each block-2
position. That is $eK(3K+2)\le5eK^2$ primes, which exist for large $K$ by Lemma~\ref{lem:primes}. Take $K$ so large
that also $Y>\max(y_0,Q,n_1)$. Let $M$ be the product of $p^{a+1}$ over the reserved primes, and $M^*:=MQ$. Then
$\log M\le(a+1)\cdot5eK^2\log(2K^3)=O(K^2\log K)$. The moduli are pairwise coprime, because every reserved prime
exceeds $Q$. By the Chinese remainder theorem choose $r\in[0,M^*)$ such that every $N\equiv r\pmod{M^*}$ satisfies:
\begin{itemize}[leftmargin=2em]
  \item $P\equiv p^a\pmod{p^{a+1}}$ for every block position $P$ and every prime $p$ reserved for $P$;
  \item $n_0\equiv B\pmod Q$.
\end{itemize}
Then $p^a\parallel P$ for every prime $p$ reserved for $P$, and all these primes exceed $y_0$. By (F$_a$),
\begin{equation}\label{eq:blocks}
  \ell^{e(K+1)}\mid\Theta(N+j),\qquad \ell^{e(2K+1)}\mid\Theta(n_0+j)\qquad(1\le j\le K).
\end{equation}

\emph{The $\ell$-adic identity.} Multiply $\alpha/\beta=\sum\Theta(n)b^{-n}$ by $\beta b^{n_0}$. Then use
$b^KT_{n_0}=Z_2+T_{n_0+K}$ and multiply by $b^K$. This gives
\begin{equation}\label{eq:diamond}
  b^K\bigl[\alpha b^{n_0}-I-\beta B_1-\beta\Theta(n_0)\bigr]=\beta Z_2+\beta T_{n_0+K},
\end{equation}
where
\begin{gather*}
  I:=\beta\sum_{n\le N}\Theta(n)b^{n_0-n},\qquad
  B_1:=\sum_{j=1}^K\Theta(N+j)b^{K+1-j},\\
  Z_2:=\sum_{j=1}^K\Theta(n_0+j)\,b^{K-j}.
\end{gather*}
Since $n_0-n\ge K+1$ for $n\le N$, and by \eqref{eq:blocks}:
\[
  v_\ell(I)\ge v+e(K+1),\qquad v_\ell(B_1)\ge e(K+2),\qquad v_\ell(Z_2)\ge e(2K+1).
\]
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item The left side of \eqref{eq:diamond} and $\beta Z_2$ are divisible by $\ell^{eK}$, hence so is the integer
    $\beta T_{n_0+K}$. So if $|\beta T_{n_0+K}|<2^K\le\ell^{eK}$, then $T_{n_0+K}=0$.
  \item If $T_{n_0+K}=0$, then the bracket in \eqref{eq:diamond} has valuation $\ge e(2K+1)+v-eK=e(K+1)+v$. Moreover
    $v_\ell(\alpha b^{n_0})\ge en_0\ge e(K+1)$, and $v_\ell(I),v_\ell(\beta B_1)\ge e(K+1)+v$. Hence
    $v_\ell(\beta\Theta(n_0))\ge e(K+1)$, hence $v_\ell(\Theta(n_0))\ge e(K+1)-v\ge K+1-v$.
  \item Consequently, if also $|\Theta(n_0)|<2^{K+1-v}$, then $\Theta(n_0)=0$.
\end{enumerate}

\emph{Averaging.} Put $N_t:=r+tM^*$ and $n_0(t):=N_t+K+1$ for $0\le t<M^*$. Let $x$ be $n_0(t)$ or
$n_0(t)+K+i$ with $1\le i\le L$, and let $p$ be a prime reserved for a block position $P$. Then $x-P=\delta$ with
$1\le|\delta|\le2K+L=Y-1<p$. Since $p\mid P$, we get $x\equiv\delta\not\equiv0\pmod p$. Hence $\gcd(x,M)=1$. Each
of the shifted sequences $t\mapsto n_0(t)+\sigma$, $\sigma\in\{0\}\cup\{K+i:1\le i\le L\}$, runs through one class
$c\bmod M^*$ with $\gcd(c,M)=1$ and $1\le c\le M^*+Y\le M^{*2}$. By Lemma~\ref{lem:tau} the means over $t$ of
\[
  Q_1(t):=\tau(n_0(t)),\qquad Q_2(t):=\sum_{i=1}^L\tau(n_0(t)+K+i)\,b^{-i}
\]
are both at most $\mu:=Q(4\log M^*+9)=O(K^2\log K)$. By Markov's inequality, fewer than $M^*/3$ values of $t$ have
$Q_1(t)>3\mu$, and likewise for $Q_2$. Fix $t$ with $Q_1(t),Q_2(t)\le3\mu$. For $i>L$ we have
$|\Theta(n)|\le2C\sqrt n$ and $n=n_0(t)+K+i\le2M^{*2}+i$. So
\[
  \sum_{i>L}|\Theta(n_0(t)+K+i)|\,b^{-i}\le2C\sum_{i>L}\bigl(2M^*+\sqrt i\bigr)2^{-i}\le C
\]
for large $K$, because $\log M^*=O(K^2\log K)$ and $L=K^3-2K-1$. Therefore
\[
  |\beta T_{n_0+K}|\le\beta C(3\mu+1)<2^K,\qquad |\Theta(n_0)|\le3C\mu<2^{K+1-v}
\]
for large $K$. By (i)--(iii), $\Theta(n_0)=0$. Here $n_0\equiv B\pmod Q$, and $n_0>N+1\ge p^a>Y>n_1$ for any prime
$p$ reserved for $N+1$.
\end{proof}

\begin{remark}
Block~1 is what makes the argument work. Without it ($N=n_0-1$), the head $I$ carries only the factor $b\beta$, and
step (ii) yields only $v_\ell(\Theta(n_0))\ge e$, which does not grow with $K$. In \cite{Duv11,DT19} both blocks are
divisible by a large power of $q$. Every term of the expansion except $\Theta(n_0)$ and the tail is then an integer
after scaling. Here only $\ell$-adic smallness is available, and \eqref{eq:diamond} together with (i)--(ii) is the
substitute.
\end{remark}

\section{Linear independence: Theorems C and C$'$}\label{sec:C}

\begin{lemma}[nonvanishing]\label{lem:N}
Let $s\ge2$ and $h\ge1$. Let $c_1,\dots,c_h\in\ZZ$, not all zero, and put
$\Theta(n):=\sum_{j\le h,\ j\mid n}c_jF_s(n/j)$. Let $j_0:=\min\{j:\ c_j\neq0\}$ and $P_h:=\prod_{p\le h}p$. Then
$\Theta(j_0t)=c_{j_0}F_s(t)\neq0$ for every $t\ge1$ with $t\equiv1\pmod{P_h}$.
\end{lemma}

\begin{proof}
Since $t$ has no prime factor $\le h$, any $j\le h$ dividing $j_0t$ is coprime to $t$ and so divides $j_0$. For
$j\mid j_0$ we have $\gcd(j_0/j,t)=1$, so $F_s(j_0t/j)=F_s(j_0/j)F_s(t)$ by Lemma~\ref{lem:lambert}. Hence
$\Theta(j_0t)=F_s(t)\sum_{j\mid j_0}c_jF_s(j_0/j)=c_{j_0}F_s(1)F_s(t)$, because $c_j=0$ for $j<j_0$. Finally
$F_s(t)\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~C$'$]
Let $\ell\le s$ be a prime factor of $b$. Suppose $c_0+\sum_{j\le h}c_jS_s(b^j)=0$ with $c_j\in\ZZ$ and
$(c_1,\dots,c_h)\ne0$. By Lemma~\ref{lem:lambert} and absolute convergence,
\[
  \sum_{n\ge1}\Theta(n)b^{-n}=\sum_{j\le h}c_j\sum_{m\ge1}F_s(m)b^{-jm}=-c_0\in\QQ,
\]
with $\Theta$ as in Lemma~\ref{lem:N}. We check the hypotheses of Theorem~D with $a:=\ell-1\ge1$ and $y_0:=h$.
\begin{itemize}[leftmargin=2em]
  \item (G) holds with $C=\sum|c_j|$, since $F_s(n/j)\le\tau(n/j)\le\tau(n)$.
  \item (F$_a$): let $p_1,\dots,p_m>h$ be distinct primes with $p_i^{a}\parallel n$. For $j\le h$ with $j\mid n$
    we have $p_i\nmid j$, hence $p_i^a\parallel n/j$. By multiplicativity $F_s(n/j)$ is divisible by
    $\prod_iF_s(p_i^{\ell-1})=\prod_i\min(\ell,s)=\ell^m$. So $\ell^m\mid\Theta(n)$.
\end{itemize}
By Theorem~D with $Q=j_0P_h$ and $B=j_0$, $\Theta$ vanishes at some $n\equiv j_0\pmod{j_0P_h}$, that is, at some
$n=j_0t$ with $t\equiv1\pmod{P_h}$. This contradicts Lemma~\ref{lem:N}.
\end{proof}

\begin{proof}[Proof of Theorem~C]
This is Theorem~C$'$ with $s=2$ and $\ell=2$.
\end{proof}

\begin{remark}[negative bases]
Theorem~D and Theorem~C$'$ hold verbatim for integers $b\le-2$. Neither proof uses the sign of $b$: replace $b^{-i}$
by $|b|^{-i}$ in the size estimates, and note $v_\ell(b)=v_\ell(|b|)$. Lemma~\ref{lem:lambert} holds for $|x|\ge2$.
The proof of Theorem~B uses positivity and needs $b\ge2$.
\end{remark}

\section{Controls: why the argument fails where it must}\label{sec:controls}

Items (a)--(d) below are planted rational relations. Any correct proof must fail on them, and we name the step where
ours does. Items (e) and (f) are not relations; they show why two normalisations in the statements are needed.

\begin{remark}\label{rem:controls}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{M\"obius.} $\sum_n\mu(n)/(b^n-1)=1/b$, since $\sum_{d\mid m}\mu(d)=[m=1]$. Here the hypotheses of
    Theorem~B already fail: the coefficients are not $f_A$ for a set containing $1$. The proof would break at
    positivity: $T_N=0$ for $N\ge1$, so \eqref{eq:lower} fails. In the setting of Theorems~D and~C$'$,
    $\Theta=[n=1]$ satisfies (G) and (F$_a$), and the conclusion of Theorem~D is true. What fails is
    Lemma~\ref{lem:N}: $\Theta$ vanishes on every progression beyond $n=1$, which cannot happen for $\Theta$ built
    from finitely many $F_s(n/j)$, since $F_s(t)\ge1$. Item (b) makes this a test of Theorem~C$'$ itself.
  \item \emph{An infinite relation among the $S(b^j)$.} Let $c_j:=\lambda(j)2^{\omega(j)}$, with $\lambda$ Liouville's
    function. This is the Dirichlet inverse of $2^{\omega}$: both are multiplicative, and on prime powers
    $\sum_{i=0}^{k}c_{p^i}2^{\omega(p^{k-i})}=0$ for $k\ge1$. Since $|c_j|\le\tau(j)$, the double series converges
    absolutely, and
    \[
      \sum_{j\ge1}c_j\,S(b^j)=\sum_{n\ge1}\Bigl(\sum_{jm=n}c_j2^{\omega(m)}\Bigr)b^{-n}=\frac1b .
    \]
    So infinitely many of the $S(b^j)$ do satisfy a rational relation, and the proof of Theorem~C$'$ must use that
    $h$ is finite. It does. Here $\Theta=[n=1]$, and the step that fails is Lemma~\ref{lem:N}: without a bound $h$
    there is no modulus $P_h$, and the only $t$ free of all primes is $t=1$, so there is no progression on which
    $\Theta$ is nonzero. The verifications of (G), with $C=\sum_j|c_j|=\infty$, and of (F$_a$), with $y_0=h$, also use
    finiteness of $h$, although for $\Theta=[n=1]$ these two hypotheses happen to hold for trivial reasons.
    Truncating at any finite $h$ gives $\sum_{j\le h}c_jS(b^j)$, which is irrational for even $b$ by Theorem~C.
    The relation in (a) has the same $\Theta$.
  \item \emph{Euler's function.} $\sum_n\varphi(n)/(b^n-1)=\sum_m m\,b^{-m}=b/(b-1)^2$. Here the coefficient is $m$,
    and the hypotheses fail: $m$ is not $f_A$ for a set $A$ (it exceeds $\tau(m)$ for $m\ge3$), and in Theorem~D both (G) and
    (F$_a$) fail. A hypothetical analogue of the forcing step of Theorem~B would need $\ell^K\mid N+j$ for $K$
    consecutive $j$, which is impossible. Equivalently, the analogue of $c_A(p^a)$ is $p^a$, which is divisible by
    $\ell$ only for $p=\ell$, so $\cP$ would be finite.
  \item \emph{Adjoining a non-member.} Let $A=A_2$ and compare $S_A(b)$ with $S_A(b)+1/(b^4-1)$; note $4\notin A$.
    The difference has coefficients $\Theta(n)=[4\mid n]$, its value $1/(b^4-1)$ is rational, and $\Theta\equiv1$ on
    the progression $0\bmod4$. So Theorem~D's conclusion is false here, and its hypothesis must fail. Indeed (G)
    holds, but (F$_a$) fails for every $a$: $n=4\prod_ip_i^a$ has $\Theta(n)=1$. In the proof the failure is at the
    forcing step \eqref{eq:blocks}. Every $K\ge4$ consecutive block positions contain a multiple of~$4$, and the
    congruences modulo $p^{a+1}$ with $p>Y\ge4$ cannot remove it. So $v_\ell(B_1)\le4e<e(K+1)$. The same failure
    blocks Theorem~B for the coefficient $2^{\omega(n)}+[4\mid n]$, which is odd on multiples of $4$ and not
    multiplicative. (That number is irrational anyway for even $b$, by Theorem~A.)
  \item \emph{The normalisation $1\notin A$.} $S_{A_2\setminus\{1\}}(b)=S(b)-1/(b-1)$ has coefficients
    $2^{\omega(m)}-1$, which are odd. Theorem~B does not apply to it directly, but its irrationality is equivalent
    to Theorem~A. This is the parity obstruction noted in \cite{Cook26}.
  \item \emph{The exponent $a$ must match $\ell$.} For cubefree exponents ($s=3$) and $\ell=2$, the choice $a=2$
    fails because $F_3(p^2)=3$ is odd. One must take $a=\ell-1=1$. For $\ell=3$ the choice $a=2$ works, since
    $F_3(p^2)=3$.
\end{enumerate}
\end{remark}

\begin{remark}[odd bases and squarefree exponents]\label{rem:odd}
Let $b$ be odd and $A=A_2$. Every prime $\ell\mid b$ is odd, and $\ell\nmid2^{\omega(n)}$, so (F$_a$) fails for
every $a$, and so does the forcing step of Theorem~B. More generally, for $A_s$ the method needs a prime factor of
$b$ that is at most $s$, since $F_s(p^a)=\min(a+1,s)$. The Chinese remainder theorem forces only lower bounds on
$\omega(N+j)$. The residue of $2^{\omega(N+j)}$ modulo $\ell^K$, however, depends on the exact value of
$\omega(N+j)$ modulo the multiplicative order of $2$. Controlling this jointly for $K$ consecutive integers is a
Chowla-type correlation problem, and we do not know how to attack it. Problem~\ref{prob:odd} remains open.
\end{remark}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}